%% file: c149_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{%
  \usepackage{txfonts}%
  \pdfmapfile{+txfonts.map}\pdfmapline{+rtxptmb NimbusRomNo9L-Medi "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmb8a.pfb}%
\pdfmapline{+rtxptmbo NimbusRomNo9L-Medi ".167 SlantFont TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmb8a.pfb}%
\pdfmapline{+rtxptmbi NimbusRomNo9L-MediItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmbi8a.pfb}%
\pdfmapline{+rtxptmr NimbusRomNo9L-Regu "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmr8a.pfb}%
\pdfmapline{+rtxptmro NimbusRomNo9L-Regu ".167 SlantFont TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmr8a.pfb}%
\pdfmapline{+rtxptmri NimbusRomNo9L-ReguItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmri8a.pfb}%
\pdfmapline{+rtxphvr NimbusSanL-Regu "TeXBase1Encoding ReEncodeFont" <tx8r.enc <uhvr8a.pfb}%
\pdfmapline{+rtxphvro NimbusSanL-Regu ".167 SlantFont TeXBase1Encoding ReEncodeFont" <tx8r.enc <uhvr8a.pfb}%
\pdfmapline{+rtxphvb NimbusSanL-Bold "TeXBase1Encoding ReEncodeFont" <tx8r.enc <uhvb8a.pfb}%
\pdfmapline{+rtxphvbo NimbusSanL-Bold ".167 SlantFont TeXBase1Encoding ReEncodeFont" <tx8r.enc <uhvb8a.pfb}%
}
\SetMathAlphabet{\mathsf}{normal}{OT1}{cmss}{m}{n}
\SetMathAlphabet{\mathsf}{bold}{OT1}{cmss}{bx}{n}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Unequal-noise information profiles with a prescribed quantum helper spectrum},pdfauthor={Mark Gladden},pdfsubject={C149 / C003-B}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Proj}{Proj}
\newcommand{\id}{\mathrm{id}}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\Nchan}{\mathcal N_\varepsilon}
\renewcommand{\Cap}{\mathcal C}
\newcommand{\Yfun}{\mathcal Y}
\newcommand{\Hbar}{\overline H}
\newcommand{\figfile}[2]{\IfFileExists{figures/#1}{\includegraphics[width=\columnwidth]{figures/#1}}{\fbox{\parbox{0.92\columnwidth}{#2. Generate figures with \texttt{python ../scripts/make\_figures.py}.}}}}
\title{Unequal-noise information profiles\\with a prescribed quantum helper spectrum}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{\small Scientific freeze 14 November 2026 \enspace\textperiodcentered\enspace Private revision v0.7, 5 December 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study relative-entropy information profiles for a binary measure-and-prepare channel with an untouched quantum helper whose marginal is prescribed for both input states. The prepared qubits approach nonorthogonal pure states at rates $\varepsilon^\alpha$ and $\varepsilon^\beta$. At input divergence of order $\log(1/\varepsilon)$, we derive a compact leading profile for every fixed finite faithful helper. Exact-input and budget constraints, with faithful or finite-relative-entropy supported states, have the same limit. For a nontracial qubit helper, the explicit profile is nonconcave when the noise rates differ. Its sharp condition-number envelope can be attained by changing the finite helper spectrum, exposing the restriction imposed by prescribing the whole spectrum. Under an explicit sufficient condition, repeated two-point spectra reduce to an exact allocation among equally weighted qubit blocks, with an upper bound for arbitrary compatible matrices. At $p=4/5$, overlap $c=1/2$ and $(\alpha,\beta)=(1,2)$, this yields a rank-four allocation switch, an exact rank-eight value and an integer-rounding deficit in the sequential noise-then-rank limit. The attaining constructions use separable pairs; the qubit gain over commuting helper blocks requires no entanglement.
\end{abstract}
\vspace{0.5em}]
\input{sections/01_introduction}
\input{sections/02_model}
\input{sections/03_fixed_spectrum}
\input{sections/04_qubit}
\input{sections/05_envelope}
\input{sections/06_allocation}
\input{sections/07_discussion_verification}
\clearpage
\onecolumn
\appendix
\input{sections/A_fixed_spectrum_proof}
\input{sections/B_scalar_and_envelope}
\input{sections/C_allocation_proof}
\input{sections/D_optimizer_reductions}
\input{sections/E_evidence}
\input{sections/F_acknowledgments}
\begingroup\small
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}

%% file: sections/01_introduction.tex
\section{Introduction}
A contraction coefficient compresses a channel's behavior into a single worst-case ratio. A more detailed question fixes the amount of input distinguishability and asks how much can remain at the output. Here distinguishability is quantum relative entropy, and an untouched quantum helper is a reference system retained with the output. Both compared input states must have the same \emph{specified} helper marginal. The helper alone therefore has the same state under both hypotheses; its correlations with the label can still affect the distinguishability retained at the joint output. We ask how its spectrum constrains information retention when a noisy preparation channel approaches a rank-deficient limit.

The main distinction is between prescribing a marginal and prescribing only its condition number. These are not interchangeable resources. For the binary preparation model below, a qubit helper has an explicit, generally nonconcave leading information curve. Allowing additional classical flags can raise that curve without increasing the condition number, but those flags alter the helper spectrum. Fixing the full spectrum prevents unrestricted concavification.

\paragraph{Results and mechanism.}
Preparation noise caps logarithmic reference-eigenvalue rates, while the prescribed marginal imposes weighted orthogonality on their positive-rate spaces. Theorem~\ref{thm:fixed} turns these constraints into a compact optimization by bounding arbitrary moving input pairs and constructing faithful pairs with the exact marginal and requested input. The remaining theorems evaluate or bound that optimization under different helper constraints:
\begin{center}\small
\begin{tabularx}{\columnwidth}{@{}p{0.41\columnwidth}X@{}}
\toprule
Helper constraint & Leading profile\\\midrule
Fixed finite spectrum $\tau$ & Compact $H_\tau$ (Theorem~\ref{thm:fixed})\\
Fixed qubit spectrum $(p,q)$ & Explicit $H$ (Theorem~\ref{thm:qubit})\\
Condition number at most $K$; spectrum may vary & Sharp envelope $\Hbar$ (Theorem~\ref{thm:envelope})\\
Fixed repeated spectrum $\tau_N$; sufficient anchor & Allocation $H_N$ (Theorem~\ref{thm:allocation})\\
\bottomrule
\end{tabularx}
\end{center}
In every row the helper is fixed before the noise limit. Envelope attainment may choose a different finite spectrum at each input point. The allocation theorem instead bounds arbitrary compatible complex matrices at the prescribed $\tau_N$. Its rank-four switch and integer-weight deficit are consequences of this matrix converse. Sections~\ref{sec:qubit} and \ref{sec:allocation} work through one certified parameter choice.

\paragraph{Relation to earlier work.}
Hiai and Ruskai compare quantum contraction coefficients, including classical-to-quantum channels and explicit qubit examples \cite[Sections~5--6]{HiaiRuskai}. We retain the input-divergence scale and the helper marginal instead of optimizing only a ratio. Polyanskiy and Wu introduce nonlinear Dobrushin curves and general divergence-budget curves, including relative entropy, under classical input-cost constraints \cite[Sections~2 and 3.2]{PolyanskiyWu}; their Remark~1 distinguishes a nonincreasing curve-to-input ratio from concavity. Huber, K\"onig, and Tomamichel study energy-constrained quantum \emph{trace-distance} curves with certified global optimization \cite[Section~4]{HuberKoenigTomamichel}. More recently, Nuradha, George, and Hirche develop nonlinear quantum hockey-stick profiles \cite[Section~4]{NuradhaGeorgeHirche}. These are close precedents for asking for a whole curve. None of those formulations imposes the prescribed-helper relative-entropy constraint studied here.

Hirche, George, Nuradha, and Wilde distinguish complete contraction with equal reference marginals from conditional contraction with a marginal-divergence subtraction \cite[Section~2.2]{HircheEtAl}. They identify nonlinear contraction with reference systems as a further direction \cite[Section~9]{HircheEtAl}. We address one specific instance: a prescribed faithful reference marginal in a two-floor singular-noise limit, retaining the entire leading input-scale profile. LaRacuente and Smith show that arbitrarily weak quantum noise can cause arbitrarily large relative information losses \cite{LaRacuenteSmith}; weak-noise fragility alone is therefore not our claim. Eriksson's complete-contraction support criterion uses faithful separable inputs whose common reference marginal varies and approaches a singular limit \cite[Theorem~6.1]{Eriksson}. Here the faithful helper marginal is fixed before the preparation noise vanishes. Our results determine leading constrained relative entropies, not channel capacities or a general mutual-information contraction law.

The proofs combine standard spectral-subspace arguments, weighted-angle inequalities \cite{LinSinnamon}, the two-projection decomposition \cite{Halmos,FoulisJencovaPulmannova}, inverse compression \cite{HansenPedersen}, and the positive-part variational formula \cite{AudenaertEtAl} with the physical marginal constraint. The main text states and interprets the results; Appendices~\ref{app:fixed}--\ref{app:reductions} supply the analytic proofs. Selected Lean coverage is documented separately in Section~\ref{sec:formal} and Appendix~\ref{app:evidence}.

%% file: sections/02_model.tex
\section{Model and limiting question}\label{sec:model}
Let $A=\C^2$ be a binary input label, $B=\C^2$ the prepared output, and $R=\C^n$ an untouched helper. On the positive support of the helper marginal, fix
\[
\tau>0,\qquad \Tr\tau=1.
\]
An ambient zero eigenspace may be removed. All positive eigenvalues of $\tau$, and $n$, are fixed before taking the noise limit. A simultaneous unitary change of helper basis preserves both relative entropies and commutes with the channel. Thus fixing $\tau$ is equivalent, for the profile value, to fixing its spectrum; its eigenbasis is not an additional resource. The channel is
\begin{equation}\label{eq:channel}
\Nchan(X)=\sum_{i=0}^1\bra{i}X\ket{i}\,\sigma_i(\varepsilon).
\end{equation}
The prepared density matrices approach $P_i=\ket{\psi_i}\bra{\psi_i}$, where
\[
0<c=\abs{\ip{\psi_0}{\psi_1}}<1,\qquad a=1-c^2.
\]
Thus $c$ is the overlap, not its square. Fix $0<\alpha\leq\beta<\infty$. For some constants $\kappa,M_{\mathrm{noise}}>0$, independent of sufficiently small $\varepsilon$,
\begin{equation}\label{eq:noise}
\begin{aligned}
\sigma_0&\succeq\kappa\varepsilon^\alpha I,&
\norm{\sigma_0-P_0}&\leq M_{\mathrm{noise}}\varepsilon^\alpha,\\
\sigma_1&\succeq\kappa\varepsilon^\beta I,&
\norm{\sigma_1-P_1}&\leq M_{\mathrm{noise}}\varepsilon^\beta.
\end{aligned}
\end{equation}
Here $\|\cdot\|$ is the operator norm. A concrete example is
\[
\sigma_i(\varepsilon)=(1-\varepsilon^{\gamma_i})P_i+\varepsilon^{\gamma_i}I/2,
\qquad (\gamma_0,\gamma_1)=(\alpha,\beta).
\]
The assumptions also allow different, noncommuting noise shapes; no derivative in $\varepsilon$ is required. Small noise refers to the impurity of the prepared states: the limiting channel still measures the label and prepares nonorthogonal states. Put $T=\log(1/\varepsilon)$.

We use natural logarithms and
\[
D(\rho\Vert\eta)=\Tr\rho(\log\rho-\log\eta),
\]
with $D<\infty$ only when $\supp\rho\subseteq\supp\eta$. Define the exact-input profile
\begin{equation}\label{eq:profile}
F_\varepsilon^\tau(x)=\sup_{\substack{\rho_R=\eta_R=\tau\\D(\rho\Vert\eta)=x}}
D\bigl((\Nchan\otimes\id_R)(\rho)\,\Vert\,
(\Nchan\otimes\id_R)(\eta)\bigr).
\end{equation}
Here $\rho,\eta$ are density matrices on $A\otimes R$, $x\geq0$ is finite, and coherent label inputs are allowed. We call a state faithful when it is positive definite on this space. We also consider the budget version $D(\rho\Vert\eta)\leq x$, and the restriction of either version to faithful states. Equality of their leading limits below does not identify their finite-noise optimizers. The coefficient $\xi$ will denote the limit of $x/T$, not the physical input divergence $x$. In particular, fixed $x$ gives the normalized limit zero; the nontrivial curves describe input divergences growing with $T$.

Pinching the label leaves the output unchanged and cannot increase input relative entropy. Write pinched comparison and reference states as
\begin{equation}\label{eq:blocks}
C=C_0\oplus C_1,\quad S=A_0\oplus A_1,
\qquad C_0+C_1=A_0+A_1=\tau.
\end{equation}
After basis and phase choices, put
\begin{equation}\label{eq:V}
V=\begin{pmatrix}1&c\\0&\sqrt a\end{pmatrix}\otimes I_R.
\end{equation}
The limiting pure-output matrices are $VCV^*$ and $VSV^*$. Because pinching may lower the input cost, the upper proof uses a budget constraint; the lower proof restores the exact requested input rather than assuming pinching preserves it.

\paragraph{Notation guide.}
We use $C_i$ for comparison blocks and $A_i$ for reference blocks; neither is individually normalized. The matrices $G_i$ below record reference eigenvalue rates, while $B_i(G)$ record their output contributions. The general profile is $H_\tau$, the qubit profile is $H$, the rank-$2N$ repeated-spectrum profile is $H_N$, and its condition-number envelope is $\overline H$. In Section~\ref{sec:qubit}, the scalar $\mathcal C(z)$ is a cost, distinct from the comparison state $C$.

%% file: sections/03_fixed_spectrum.tex
\section{The fixed-spectrum limit}\label{sec:fixed}
An eigenvalue of the reference of size $e^{-\gamma T}$ contributes its comparison mass times $\gamma$ to the normalized input cross-entropy. At the output, the preparation noise truncates this rate. The finite-dimensional variables that survive are therefore capped eigenvalue exponents, not density matrices. Let
\begin{equation}\label{eq:compat}
0\preceq G_0\preceq\beta I,\quad
0\preceq G_1\preceq\alpha I,\quad G_0\tau G_1=0.
\end{equation}
The last condition is a matrix equality. It says that the two ranges are orthogonal for the $\tau$-weighted inner product; in particular, their ranks sum to at most $n$.

For $t>0$, take orthonormal frames $U_t,W_t$ of the ranges of $\one_{(t,\infty)}(G_0)$ and $\one_{(t,\infty)}(G_1)$. Define
\begin{equation}\label{eq:Q}
Q_t=\frac1a
\begin{pmatrix}I&-cU_t^*W_t\\-cW_t^*U_t&I\end{pmatrix},
\end{equation}
with empty blocks in their natural dimensions, and
\begin{equation}\label{eq:Bi}
\begin{aligned}
B_0(G)&=\int_0^\beta U_t[Q_t^{-1}]_{00}U_t^*\dd t,\\
B_1(G)&=\int_0^\beta W_t[Q_t^{-1}]_{11}W_t^*\dd t.
\end{aligned}
\end{equation}
For $t>\alpha$, $W_t$ is empty, so the upper integration limit $\beta$ in both expressions causes no extra label-one contribution. These are finite sums over intervals between eigenvalues. They are independent of the frame choices, and
\begin{equation}\label{eq:Bbounds}
aG_i\preceq B_i(G)\preceq G_i.
\end{equation}
For $0\preceq C_0\preceq\tau$ and $C_1=\tau-C_0$, set
\begin{equation}\label{eq:XY}
X=\Tr(C_0G_0+C_1G_1),\qquad
Y=\Tr(C_0B_0+C_1B_1),
\end{equation}
and define
\begin{equation}\label{eq:Htau}
H_\tau(\xi)=\max\{Y:\ \eqref{eq:compat},\ 0\preceq C_0\preceq\tau,\ X\leq\xi\}.
\end{equation}

\begin{theorem}[Prescribed-spectrum leading profile]\label{thm:fixed}
Under \eqref{eq:noise}, for every nonnegative finite sequence $x_\varepsilon$ with $x_\varepsilon/T\to\xi<\infty$,
\begin{equation}\label{eq:limit}
\frac{F_\varepsilon^\tau(x_\varepsilon)}{T}\longrightarrow H_\tau(\xi).
\end{equation}
The same limit holds for all four exact/budget and faithful/supported variants. In particular, $F_\varepsilon^\tau(\xi T)/T$ converges locally uniformly for $\xi\geq0$. The maximum in \eqref{eq:Htau} exists. The function $H_\tau$ is nondecreasing and $1$-Lipschitz, $H_\tau(0)=0$, and $H_\tau(\xi)/\xi$ is nonincreasing for $\xi>0$. Moreover,
\begin{equation}\label{eq:elementarybounds}
a\min\{\xi,\beta\}\leq H_\tau(\xi)\leq\min\{\xi,a\beta\}.
\end{equation}
If $x_\varepsilon/T\to\infty$, the normalized physical profile tends to $a\beta$.
\end{theorem}

The cap on $G_0$ is $\beta$, although $\sigma_0$ has noise exponent $\alpha$. This crossing is physical. When the reference has little label-zero weight, its output is close to the label-one preparation, whose floor has exponent $\beta$. More precisely, uniformly over the reference blocks,
\begin{equation}\label{eq:crossed}
(\Nchan\otimes\id)(S)\asymp
V\bigl[(A_0+\varepsilon^\beta I)\oplus
(A_1+\varepsilon^\alpha I)\bigr]V^*.
\end{equation}
Here $\asymp$ means two-sided positive Loewner bounds by fixed constants, not entrywise or relative small-eigenvalue approximation.

The inverse in \eqref{eq:Q} is equally important. Under congruence by $V$, exponentially small eigenspaces approach \emph{inverse-dual} spaces $V^{-*}K$, rather than $VK$. Integrating their comparison masses gives \eqref{eq:Bi}. Appendix~\ref{app:fixed} proves the all-pairs upper bound and constructs an exact-input faithful realization with marginal $\tau$. Neither part requires the reference eigenvalues to stay above the physical noise scale.

\paragraph{How the reduction is proved.}
Appendix~\ref{app:fixed} first obtains reference-uniform Loewner bounds, then extracts limiting spectral thresholds from arbitrary moving pairs. The reverse construction realizes every compatible rate configuration with the exact marginal; raw-rate padding and a continuous calibration recover the exact input divergence. This separates an upper bound on all pairs from a chosen attaining family. Ordinary expansions about a fixed state, including the support-preserving and support-extending regimes studied by Grace and Guha \cite{GraceGuha}, do not by themselves supply this uniform moving-pair argument.

Appendix~\ref{app:reductions} gives a one-additional-rate reduction and a scalar dual for the comparison effect. The order of optimization matters: moving the scalar minimum outside the rate maximum generally produces a concave envelope, not $H_\tau$.

%% file: sections/04_qubit.tex
\section{An explicit qubit-helper curve}\label{sec:qubit}
Let $\tau=\diag(p,q)$, where $p\geq q>0$ and $p+q=1$, and write $H=H_\tau$. Put
\begin{equation}\label{eq:qubitparams}
r=p-q,\qquad d=4pq=1-r^2,\qquad b=\frac{a}{a+c^2d}.
\end{equation}
When both labels have a positive-rate direction, choose unit vectors $u,w$ with $u^*\tau w=0$. Their Euclidean separation is measured by $z=1-|u^*w|^2$. The prescribed spectrum restricts $z$ to $[d,1]$; $z=1$ gives orthogonal directions. Appendix~\ref{app:qubit} derives this geometry and the comparison masses. For $d\leq z\leq1$ define
\begin{equation}\label{eq:scalarfunctions}
\begin{aligned}
B(z)&=\frac{a}{a+c^2z},&w(z)&=zB(z),\\
m(z)&=\frac{z+\sqrt{z(z-d)}}2,&L(z)&=w(z)-az,\\
\Cap(z)&=\alpha z+(\beta-\alpha)m(z),\\
\Yfun(z)&=\alpha w(z)+(\beta-\alpha)a\,m(z).
\end{aligned}
\end{equation}
Here $B(z)$ is the output per unit of input cost for matched rates, and $m(z)$ is the larger available comparison mass. The qubit profile is the scalar allocation
\begin{equation}\label{eq:Gz}
\begin{aligned}
H(\xi)&=\max\left\{a\min(\xi,\beta),\ \max_{d\leq z\leq1}G_z(\xi)\right\},\\
G_z(\xi)&=B(z)\min(\xi,\alpha z)\\
&\quad+a\min\bigl((\xi-\alpha z)_+,(\beta-\alpha)m(z)\bigr).
\end{aligned}
\end{equation}
The first segment buys matched rates on two compatible low directions; the second spends additional input on the direction with the larger available mass and the cleaner opposite noise floor. Appendix~\ref{app:qubit} derives the masses, the spectral coefficient, and the maximization.

The scalar $\Cap(z)$ is the total cost available at geometry $z$; $\Yfun(z)$ is its output. Evaluating \eqref{eq:Gz} gives the branches below. Put
\begin{equation}\label{eq:zs}
z_s=\max\left\{d,\frac{\sqrt a}{1+\sqrt a}\right\},\qquad
\xi_s=\Cap(1)=\alpha q+\beta p.
\end{equation}

\begin{theorem}[Qubit helper]\label{thm:qubit}
For $p>q$ and $\alpha<\beta$, write $H=H_{\diag(p,q)}$. Then
\begin{equation}\label{eq:qubitcurve}
H(\xi)=
\begin{cases}
b\xi,&0\leq\xi\leq\alpha d,\\
\alpha w(\xi/\alpha),&\alpha d\leq\xi\leq\alpha z_s,\\
a\xi+\alpha L(z_s),&\alpha z_s\leq\xi\leq\Cap(z_s),\\
a\xi+\alpha L(\Cap^{-1}(\xi)),
 &\Cap(z_s)\leq\xi\leq\xi_s,\\
a\xi,&\xi_s\leq\xi\leq\beta,\\
a\beta,&\xi\geq\beta.
\end{cases}
\end{equation}
Empty intervals are omitted. For $r=0$, the answer is $a\min\{\xi,\beta\}$. If instead $\alpha=\beta=\gamma$, for any $r$ the answer is
\begin{equation}\label{eq:equalfloor}
H(\xi)=
\begin{cases}
b\xi,&0\leq\xi\leq\gamma d,\\
\displaystyle\frac{a\xi}{a+c^2\xi/\gamma},&\gamma d\leq\xi\leq\gamma,\\
a\gamma,&\xi\geq\gamma.
\end{cases}
\end{equation}
\end{theorem}

The inverse in \eqref{eq:qubitcurve} can be evaluated without root finding. On its stated interval, with
$D_\xi=(\alpha+\beta)\xi-(\beta-\alpha)^2d/4$,
\begin{equation}\label{eq:Cinverse}
\Cap^{-1}(\xi)=\frac{2\xi^2}{D_\xi+
\sqrt{D_\xi^2-4\alpha\beta\xi^2}}.
\end{equation}
\paragraph{Reading the branches.}
The first two branches in \eqref{eq:qubitcurve} use matched low rates; the linear segment keeps the geometry fixed while spending input on the cleaner opposite floor. The next curved segment changes that geometry until the noncommuting gain vanishes at $\xi_s$. The product line then continues to saturation. Empty branches are omitted, so not every parameter choice displays all six pieces.

At $p=4/5$, $c=1/2$, $\alpha=1$, $\beta=2$, one has $z_s=d=16/25$: the second branch is empty. The initial segment is $75\xi/91$ up to $16/25$, followed by $3\xi/4+108/2275$ up to $24/25$. The final curved branch ends at $\xi_s=9/5$, the product line ends at $\beta=2$, and the plateau is $3/2$. Figure~\ref{fig:qubit} shows both the whole curve and the excess that its overall scale otherwise conceals.

\subsection{Nonconcavity and commuting inputs}
When $r>0$ and $\alpha<\beta$, the left derivative at $\xi_s$ is
\begin{equation}\label{eq:upjump}
H'_-(\xi_s)=a-\frac{\alpha a c^2}
{\alpha+(\beta-\alpha)p^2/r}<a=H'_+(\xi_s).
\end{equation}
Thus $H$ is not concave. In contrast, it is concave through $\xi_s$ from the left, with a strictly concave last curved branch. The equal-floor curve \eqref{eq:equalfloor} has no corresponding upward derivative jump. Its middle branch also shows why merely clipping the initial slope at the saturation height is incorrect.

For a nontracial qubit helper, requiring all four pinched helper blocks $A_i,C_i$ to commute with $\tau$ gives exactly
\begin{equation}\label{eq:commuting}
H_{\rm comm}(\xi)=a\min\{\xi,\beta\}.
\end{equation}
The unrestricted curve is strictly larger for $0<\xi<\xi_s$. The achieving constructions can nevertheless be label-diagonal, and therefore separable across label and helper. The advantage is a noncommuting-helper effect within separable pairs. Separable quantum-side-information advantages also occur in Eriksson's complete-contraction constructions \cite[Theorem~6.1]{Eriksson}. The additional distinction here is the prescribed faithful helper marginal and its full leading input-scale profile.

\begin{figure*}[t]
\centering
\begin{minipage}{0.49\textwidth}\centering
\includegraphics[width=\linewidth]{figures/qubit_profile.pdf}
\end{minipage}\hfill
\begin{minipage}{0.49\textwidth}\centering
\includegraphics[width=\linewidth]{figures/qubit_excess.pdf}
\end{minipage}
\caption{Analytic leading profiles at $p=4/5$, $c=1/2$, $\alpha=1$, $\beta=2$. Left: the qubit curve, commuting benchmark $H_{\rm comm}=3\min(\xi,2)/4$, and condition-number envelope. Right: subtraction of the commuting benchmark exposes the noncommuting gain and the envelope gap. The envelope leaves $H$ at $\xi_\dagger\simeq1.29594$; $H$ rejoins the benchmark at $\xi_s=1.8$, with an upward derivative jump. Subtracting the affine benchmark on $[0,2]$ preserves that jump. At $0.64$ the matched-rate segment ends; at $0.96$ the fixed-geometry segment ends. The same colors identify the qubit curve and envelope in both panels. These are limiting formulas, not finite-noise observations.}\label{fig:qubit}
\end{figure*}

%% file: sections/05_envelope.tex
\section{A condition-number envelope}\label{sec:envelope}
To distinguish a spectral constraint from arbitrary classical mixing, first impose only an upper bound $K>1$ on the helper condition number. In this section $H$ denotes the qubit curve with
\[
p=\frac{K}{K+1},\qquad q=\frac1{K+1},\qquad\alpha<\beta.
\]
There is a unique $z_\dagger\in(z_s,1)$ solving
\begin{equation}\label{eq:contact}
\Cap'(z_\dagger)L(z_\dagger)+
[\beta-\Cap(z_\dagger)]L'(z_\dagger)=0.
\end{equation}
Set $\xi_\dagger=\Cap(z_\dagger)$ and
\begin{equation}\label{eq:contactslope}
\lambda_\dagger=a+\alpha\frac{L'(z_\dagger)}{\Cap'(z_\dagger)}\in(0,a).
\end{equation}
The tangent at $\xi_\dagger$ passes through $(\beta,a\beta)$.

\begin{theorem}[Envelope and its quantifiers]\label{thm:envelope}
The least concave majorant of $H$ is
\begin{equation}\label{eq:envelope}
\Hbar(\xi)=
\begin{cases}
H(\xi),&0\leq\xi\leq\xi_\dagger,\\
a\beta-\lambda_\dagger(\beta-\xi),&\xi_\dagger\leq\xi\leq\beta,\\
a\beta,&\xi\geq\beta.
\end{cases}
\end{equation}
For every fixed finite faithful helper of condition number at most $K$,
\begin{equation}\label{eq:allrank}
H_\tau(\xi)\leq\Hbar(\xi).
\end{equation}
Every point of this envelope is attained by some finite helper with condition number at most $K$, but that helper's spectrum may depend on the point. This is not an attainment statement for an arbitrary prescribed spectrum.
\end{theorem}

For reference, a scalar support formula is
\begin{equation}\label{eq:Phi}
\begin{aligned}
\Phi(\lambda)=\max\Bigl\{&0,\ \beta(a-\lambda)_+,\\
&\max_{d\leq z\leq1}\bigl[\alpha(w(z)-\lambda z)\\
&\hspace{3.5em}+(\beta-\alpha)(a-\lambda)_+m(z)\bigr]\Bigr\},
\end{aligned}
\end{equation}
with $\Hbar(\xi)=\inf_{\lambda\geq0}[\lambda\xi+\Phi(\lambda)]$. The upper bound follows by decomposing the two weighted-orthogonal low spaces into principal-vector planes at each threshold, bounding their compressed helper condition numbers, and then integrating a supporting inequality. It does not assume that the same planes work at every threshold. Appendix~\ref{app:envelope} gives the proof and a finite-spectrum attainment construction.

A direct sum with common weights on both states makes relative entropy a weighted average of the block relative entropies. This explains the envelope geometrically, in the spirit of information-curve concavification \cite{PolyanskiyWu}. But freely choosing those weights generally changes the helper eigenvalues. For the fixed repeated spectrum considered next, the admissible weights are constrained; replacing its optimization by \eqref{eq:envelope} would discard the very resource being prescribed.

More explicitly, retaining a flag with weights $w_k$ gives helper marginal $\bigoplus_k w_k\tau_k$ and relative entropy $\sum_k w_kD(\rho_k\Vert\eta_k)$ when both states use those weights. The new eigenvalues are the eigenvalues of $w_k\tau_k$, not those of a preassigned $\tau$. Forgetting the flag is a different operation and need not preserve that weighted output divergence. Thus the obstruction is not a failure of convexity of the set $\{(\rho,\eta):\rho_R=\eta_R=\tau\}$; it is the lack of a free, retained flag with arbitrary weights at that fixed spectrum.

%% file: sections/06_allocation.tex
\section{Exact finite allocation for repeated spectra}\label{sec:allocation}
Fix $p>q>0$, $p+q=1$, and $\alpha<\beta$. For a positive integer $N$ let
\begin{equation}\label{eq:tauN}
\tau_N=\frac1N\diag(pI_N,qI_N),\qquad H_N=H_{\tau_N}.
\end{equation}
The helper rank is $2N$, and $H_1=H$. Up to a permutation, $\tau_N=\operatorname{diag}(p,q)\otimes I_N/N$: a qubit helper with an independent uniform $N$-valued classical flag. Here $N$ counts helper blocks, not uses of the channel. Its condition number is $p/q$ for every $N$, but its spectrum changes with $N$. The noise limit always precedes any limit in $N$.

The next theorem identifies a regime in which this equal-weight flag construction already attains the full matrix optimum. Its sufficient condition has two roles: it compensates for the loss in completing partial low spaces, and it excludes rank classes that cannot be bounded at the preferred supporting slope. Put
\begin{equation}\label{eq:chi}
\begin{gathered}
\chi(K)=\begin{cases}0,&1\leq K\leq2,\\
\dfrac{(\sqrt K-\sqrt2)^2}{K-1},&K>2,
\end{cases}\\
\delta=\chi(p/q)(b-a).
\end{gathered}
\end{equation}
Suppose there is an anchor $y_a$ such that
\begin{equation}\label{eq:anchor}
\begin{aligned}
\Cap(z_s)&<y_a<\xi_\dagger,&\frac{\beta+y_a}{2}&<\xi_s,\\
0<\lambda_a:=H'(y_a)&<a-\delta,\\
2H\!\left(\frac{\beta+y_a}{2}\right)&-H(y_a)-a\beta>0.
\end{aligned}
\end{equation}
All derivatives here are taken on the last smooth curved branch. The location inequalities keep the anchor and its midpoint with $\beta$ in the concave portion. The slope margin compensates for a possible loss on completing low spaces; the last inequality excludes the remaining under-anchor rank classes. These are sufficient conditions used by the proof, not a necessary characterization of when allocation is optimal.

\begin{theorem}[All-input finite allocation]\label{thm:allocation}
Under \eqref{eq:anchor}, for every fixed $N\geq1$ and every $\xi\geq0$,
\begin{equation}\label{eq:allocation}
H_N(\xi)=\max_{\substack{x_i\geq0\\N^{-1}\sum_i x_i\leq\xi}}
\frac1N\sum_{i=1}^N H(x_i).
\end{equation}
For $0\leq\xi\leq\beta$, this is the finite maximum
\begin{equation}\label{eq:finiteallocation}
\begin{aligned}
H_N(\xi)=\max\Bigl\{a\xi,\
\max_{\substack{1\leq m\leq N\\y_m\geq0}}
\frac{(N-m)a\beta+mH(y_m)}{N}\Bigr\},\\
y_m=\beta-\frac{N(\beta-\xi)}m.
\end{aligned}
\end{equation}
For $\xi\geq\beta$, $H_N(\xi)=a\beta$. The upper bound permits arbitrary compatible complex exponent matrices, comparison blocks, and threshold schedules. Only the existence of a maximizing leading construction with $m$ identical active qubit blocks and $N-m$ saturated product blocks is asserted.
\end{theorem}

The anchor condition is not assumed to hold for every parameter choice. It is certified at
\begin{equation}\label{eq:control}
p=\frac45,\quad c=\frac12,\quad\alpha=1,\quad\beta=2,\quad y_a=1.
\end{equation}
Here $d=16/25$, $a=3/4$, $b=75/91$, and
\begin{equation}\label{eq:anchorchecks}
\begin{aligned}
\delta&=\frac{27-18\sqrt2}{182},\\
\lambda_a&\simeq0.732313,\\
a-\delta-\lambda_a&>0.0092,\\
H(1)+\lambda_a-\tfrac32&>0.0293,\\
2H(3/2)-H(1)-\tfrac32&>\frac7{10000}.
\end{aligned}
\end{equation}
The supplied rational-interval certificate, rather than rounded decimals, verifies these inequalities. Strictness gives some open neighborhood of \eqref{eq:control}; no numerical radius is supplied.

At $p=2/3$, $c=1/2$, and $(\alpha,\beta)=(1,2)$, one has $\Cap(z_s)=2\xi_s-\beta=4/3$. The strict location inequalities in~\eqref{eq:anchor} thus admit no $y_a$ for this tuple.

\paragraph{Sampled anchor test.}
At $\alpha=1$ we screened \eqref{eq:anchor} at nine $p$ values from $0.55$ to $0.95$ (including $2/3$) and six $c$ values from $0.20$ to $0.90$. We used numerical derivatives and a $60$-point grid for $y_a$, excluding the endpoints of its search interval. At $\beta/\alpha=1.25,1.5,2,3,5$, respectively, $23$, $19$, $12$, $0$, and $0$ of the $54$ pairs passed ($54/270$ in total). These counts describe this sampled sufficient-condition test. A failed scan leaves the allocation conclusion at that point undetermined by the test.

\paragraph{Why equal-weight allocation is exact.}
The converse bounds every compatible matrix tuple by a supporting functional indexed by $j=\rank G_1$; Appendix~\ref{app:rankbounds} gives the sharp rank bounds. Its central estimate controls the loss in completing partial low spaces to a full weighted-orthogonal pair. Completion can decrease the excess output mass, but the decrease is at most $\delta$ times the missing helper mass. The slope margin in \eqref{eq:anchor} compensates for it. A two-projection decomposition then reduces the completed pair to high--low spectral planes, and the final anchor inequality excludes the remaining under-anchor ranks. This proves the converse for every input, without assuming a block-diagonal optimizer or interchanging maximum and minimum.

\subsection{Explicit dimension effects}
At \eqref{eq:control}, there is a unique crossing in $(3/2,9/5)$,
\[
\xi_c\simeq1.50783953
\]
solving $H(\xi_c)=\tfrac12[H(2\xi_c-2)+3/2]$. The interval matters: the candidates coincide again for all $\xi\geq19/10$. The rank-four leading profile is
\begin{equation}\label{eq:rankfour}
H_2(\xi)=\begin{cases}
H(\xi),&0\leq\xi\leq\xi_c,\\
\tfrac34+\tfrac12H(2\xi-2),&\xi_c\leq\xi\leq19/10,\\
\tfrac34\xi,&19/10\leq\xi\leq2,\\
\tfrac32,&\xi\geq2.
\end{cases}
\end{equation}
Before $\xi_c$, both qubit blocks can use the same input $\xi$. Between $\xi_c$ and $19/10$, one uses input $2$ and the other $2\xi-2$. Figure~\ref{fig:switch} displays the difference between these candidates. The derivative of $H_2$ jumps upward by more than $0.047$ at $\xi_c$. This is a switch of the maximizing \emph{leading allocation}, not a claimed finite-noise phase transition. For rank eight,
\begin{equation}\label{eq:rankeight}
H_4(9/5)=\frac{8433}{6200},
\qquad H(6/5)=\frac{729}{775}.
\end{equation}
The attaining allocation has one active block at $6/5$ and three saturated product blocks at input $2$ each:
\[
\frac{6/5+2+2+2}{4}=\frac95,\qquad
\frac{729/775+3(3/2)}4=\frac{8433}{6200}.
\]
All four blocks have the same prescribed normalized qubit marginal and weight $1/4$. Table~\ref{tab:values} and Fig.~\ref{fig:allocation} show the distinction from an unconstrained envelope.

\begin{table}[t]
\centering\small
\caption{Leading output at $\xi=9/5$ for \eqref{eq:control}. Each fixed helper has spectrum $(p/N)^{\times N},(q/N)^{\times N}$ and condition number $4$; the envelope allows the spectrum to vary. Decimals illustrate the analytic formulas.}\label{tab:values}
\begin{tabular}{@{}ll@{}}\toprule
Helper constraint & Leading output\\\midrule
Rank $2$ ($N=1$) & $1.350000000$\\
Rank $4$ ($N=2$) & $1.358346030\ldots$\\
Rank $8$ ($N=4$) & $8433/6200=1.360161290\ldots$\\
Condition-number envelope & $1.360263434\ldots$\\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\figfile{allocation_switch.pdf}{The rank-four allocation switch}
\caption{At \eqref{eq:control}, the gain of the asymmetric rank-four candidate over replication is $\Delta_2(\xi)=[H(2\xi-2)+3/2]/2-H(\xi)$. Its sign changes at $\xi_c\simeq1.50784$. The full rank-four profile takes the better candidate (and the product branch). The plot isolates an allocation switch in the leading limit; it does not assert a finite-noise singularity.}\label{fig:switch}
\end{figure}

\subsection{Integer weights and the sequential large-rank limit}
On the open chord interval $\xi_\dagger<\xi<\beta$, write
\begin{equation}\label{eq:theta}
\theta=\frac{\beta-\xi}{\beta-\xi_\dagger}.
\end{equation}
Only the feasible active-block counts immediately below and above $N\theta$, together with the product branch, need be checked in \eqref{eq:finiteallocation}. The envelope is attained exactly when $N\theta$ is an integer. More precisely,
\begin{equation}\label{eq:quantization}
\begin{aligned}
\Hbar(\xi)-H_N(\xi)
&=Q(\xi)\frac{\dist(N\theta,\mathbb Z)^2}{N^2}+O(N^{-3}),\\
Q(\xi)&=\frac{-H''(\xi_\dagger)(\beta-\xi_\dagger)^2}{2\theta}>0.
\end{aligned}
\end{equation}
The remainder is uniform on compact subintervals of the open chord. The integer factor can vanish, so \eqref{eq:quantization} is not a positive lower bound of order $N^{-2}$ for every $N$. The order of limits is essential: first $\varepsilon\to0$ at each fixed $N$, then $N\to\infty$. No joint dimension--noise asymptotic or dimension-uniform finite-noise onset is supplied.

\begin{figure}[t]
\centering
\figfile{allocation_gap.pdf}{Finite-spectrum deficits below the envelope}
\caption{The analytic deficit $\Hbar-H_N$ at the parameters \eqref{eq:control}. The helper rank is $2N$. Line styles distinguish ranks also in grayscale. For $\xi_\dagger<\xi<2$, zeros occur precisely when $N(2-\xi)/(2-\xi_\dagger)$ is integral. The plotting mesh includes these exact formula locations. Equal-weight allocations otherwise remain below the envelope. This plot evaluates \eqref{eq:finiteallocation}; it is not a numerical proof of the matrix upper bound.}\label{fig:allocation}
\end{figure}

%% file: sections/07_discussion_verification.tex
\section{Discussion and limitations}\label{sec:discussion}
The noise exponents and the helper spectrum play different roles. The noise exponents cap logarithmic reference eigenvalues, with the opposite preparation setting each cap. The helper fixes which low spaces are compatible and how much comparison mass they can carry. A condition number controls their angles, but does not determine the available weights of a direct-sum construction. This is why an envelope can be sharp over varying finite spectra and still exceed the answer for a particular spectrum.

The finite-allocation theorem identifies a regime in which arbitrary quantum configurations do no better, at leading order, than equal-weight qubit blocks and product blocks. It does not establish this conclusion for all $p,c,\alpha,\beta$. Outside the anchor criterion, non-block-diagonal improvements have not been excluded. For a general prescribed spectrum, \eqref{eq:Htau} is an exact compact characterization rather than a closed scalar evaluation. The optimizer reductions in Appendix~\ref{app:reductions} may assist certified computation, but a local numerical maximum is not a converse proof.

Both prepared outputs are faithful and both exponents are finite. A channel with one exactly pure preparation, a changing helper spectrum, or an interchange of the helper-dimension and noise limits falls outside the stated model. The results determine leading values, not the full finite-noise profile, a convergence rate uniform in dimension, or a unique finite-noise optimizer. Attaining separable constructions do not classify every coherent realization. Likewise, the upward corners of the limiting curves should not be read as proven finite-noise singularities.

\paragraph{A finite-noise comparison.}
At \eqref{eq:control} take $\xi=6/5$ and depolarizing preparations $\sigma_i=(1-\delta_i)P_i+\delta_i I/2$, with $(\delta_0,\delta_1)=(\varepsilon^\alpha,\varepsilon^\beta)$. Compare the qubit path of Appendix~\ref{app:fixed}.3 at $z=18/25$ with a commuting product path. At each $T=\log(1/\varepsilon)$ we solved numerically for a common multiplier on the raw rates within each construction. The two multipliers give the same exact input $D_{\rm in}/T=6/5$ with the preparation exponents fixed. The table gives rounded values of $D_{\rm out}/T$.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
$T$ & Qubit helper & Commuting product\\
\midrule
$5$ & $0.897201$ & $0.932510$\\
$10$ & $0.923818$ & $0.921107$\\
$20$ & $0.932892$ & $0.910734$\\
Leading limit & $729/775$ & $0.9$\\
\bottomrule
\end{tabular}
\end{center}
Each explicit path supplies a lower bound on its corresponding optimum. The product path has higher output at $T=5$, and the qubit path has higher output at $T=10$ and $20$. Their crossover and the size of the corrections characterize these two constructions. A finite-noise optimum, uniform error estimate, or rank switch would require separate evidence.

Two natural next questions are whether the allocation equality persists outside the sufficient anchor regime, and how the compact optimization can be evaluated for spectra with more than two distinct eigenvalues. A dimension-uniform finite-noise estimate would be a different extension; none is implied by the sequential limit here.

\section{Verification and reproducibility}\label{sec:formal}
The analytic proofs are in Appendices~\ref{app:fixed}--\ref{app:reductions}. The frozen Lean~4 and mathlib evidence \cite{Lean4,Mathlib} comprises 644 accepted canonical modules covering the physical profile, general qubit curve, condition-number envelope, conditional allocation and rounding, and selected optimizer reductions. The two final additions establish continuity of the literal source $B_i$ operators and the Bernoulli infinite-input construction. Appendix~\ref{app:evidence} maps the accepted conclusions to their domains and preserves the remaining qualifications.

The physical exports use canonical nonorthogonal preparation coordinates in \texttt{SourceNoise}, arbitrary admitted noncommuting noise shapes, and a fixed finite faithful trace-one complex helper. Supported and faithful \emph{input} states have separate statements. The sufficient anchor and the noise-then-dimension limit order remain hypotheses. Not every analytic assertion, coordinate/support transport, finite-noise information inequality or written proof route has an individual Lean export; an accepted alternative proof establishes its conclusion without certifying every intermediate step of a different argument.

The scripts evaluate analytic formulas and selected scalar certificates. The retained verification regenerated the figures and replayed the exact anchor certificate; the analytic argument proves the matrix converse. The binary64 contact evaluator rejects unresolved tangent brackets, including some admissible near-tracial helpers; this is a numerical precision limit, not an analytic restriction. Formal acceptance is the recorded 644-module run: no new Lean compilation or expanded formal coverage is claimed. The companion gives the source map, checks and build instructions; a portable clean-machine Lean release remains separate work.

%% file: sections/A_fixed_spectrum_proof.tex
\section{Proof of the prescribed-spectrum reduction}\label{app:fixed}
All constants in this appendix may depend on the fixed $\tau,c,\alpha,\beta,\kappa,M_{\mathrm{noise}},n$, but not on the reference pair or on its smallest eigenvalue. This uniformity is needed for an upper bound on a supremum over moving pairs. Only the saturation bound uses Appendix~\ref{app:envelope} at multiplier zero; that appendix's threshold support inequality is a finite-dimensional matrix argument independent of the physical limit proved here.

\subsection{Crossed floors and a uniform logarithmic reduction}
Set $\delta_0=\varepsilon^\alpha$ and $\delta_1=\varepsilon^\beta$. The assumptions imply
$\sigma_i\asymp P_i+\delta_iI$. For the lower bound, combine
$\sigma_i\succeq P_i-M_{\mathrm{noise}}\delta_iI$ and $\sigma_i\succeq\kappa\delta_iI$ with weight
$t_0=\kappa/[2(\kappa+M_{\mathrm{noise}})]$ on the first inequality. This gives
$\sigma_i\succeq t_0P_i+(\kappa/2)\delta_iI$; the upper bound is immediate.
Consequently the reference output is comparable to
\[
VSV^*+I_B\otimes D_\delta,\qquad D_\delta=\delta_0A_0+\delta_1A_1.
\]
Conjugating by $V^{-1}$ replaces the second term by
$[(V_2^*V_2)^{-1}]\otimes D_\delta$, where $V_2$ is the two-by-two factor in \eqref{eq:V}. Its fixed positive eigenvalue bounds make this comparable to $S+I_A\otimes D_\delta$. The two blocks of the latter are
\[
(1+\delta_0-\delta_1)A_0+\delta_1\tau,
\qquad
(1+\delta_1-\delta_0)A_1+\delta_0\tau.
\]
The coefficients of $A_i$ stay bounded above and below, and the positive extremal eigenvalues of $\tau$ allow replacement of $\tau$ by $I$ up to fixed factors. This proves \eqref{eq:crossed}. Denote its right side by $B_{\rm reg}$.

If $\ell B_{\rm reg}\preceq(\Nchan\otimes\id)(S)\preceq uB_{\rm reg}$, operator monotonicity of the logarithm gives an operator-norm log difference bounded by $\max(|\log\ell|,|\log u|)$. The actual comparison output differs from $VCV^*$ in norm by $O(\varepsilon^\alpha)$, whereas $\norm{\log B_{\rm reg}}\leq\beta T+O(1)$. Entropies are bounded in the fixed dimension. Uniformly over the pairs,
\begin{equation}\label{eq:uniformlog}
\frac{D((\Nchan\otimes\id)(C)\Vert(\Nchan\otimes\id)(S))}{T}
=-\frac1T\Tr[VCV^*\log B_{\rm reg}]+o(1).
\end{equation}
This argument does not make a relative perturbation estimate at a potentially superexponentially small reference eigenvalue.

\subsection{Spectral thresholds and the all-pairs upper bound}
We use the following finite-dimensional observation. Suppose $D_T$ has an orthonormal eigenbasis converging along a subsequence and eigenvalue exponents
$\gamma_j=\lim[-\log\lambda_j(D_T)/T]\in[0,\infty]$. Suppose also that $M_T\to M$ with $M$ invertible. At each positive $t$ different from these finitely many limiting exponents, the spectral projection of $M_TD_TM_T^*$ below $e^{-tT}$ converges to
\begin{equation}\label{eq:threshold}
\Proj\left(M^{-*}\operatorname{span}\{u_j:\gamma_j>t\}\right).
\end{equation}
Indeed, split $D_T$ into exact low and high parts. The high congruence has the corresponding finite-$T$ inverse-dual kernel, which converges to the space in \eqref{eq:threshold}, and a positive gap exponentially larger than $e^{-tT}$. The low congruence has norm exponentially smaller than that threshold. Min--max fixes the number of low eigenvalues, and the gapped spectral-subspace perturbation estimate makes their projection converge. Only finitely many thresholds are excluded. This is the usual spectral subspace argument; no new general perturbation theorem is required.

Now pinch any moving input pair and extract subsequences of its reference blocks, comparison blocks, eigenbases, and extended eigenvalue exponents. Cap the label-zero exponents at $\beta$ and the label-one exponents at $\alpha$, and form $G_0,G_1$ in the limiting eigenbases. A positive-rate vector lies in the kernel of its limiting reference block. Thus for $u\in\ran G_0$ and $v\in\ran G_1$,
\[
u^*\tau v=u^*(A_0+A_1)v=0,
\]
so \eqref{eq:compat} holds. The limiting comparison satisfies $0\preceq C_0\preceq\tau$.

Truncate the nonnegative input cross-entropy at the finite exponent caps \emph{before} taking the limit. The bounded comparison entropy contributes $o(T)$, and pinching does not increase the input cost. Therefore
\begin{equation}\label{eq:inputupper}
\Tr(C_0G_0+C_1G_1)\leq\liminf\frac{D(C_T\Vert S_T)}T\leq\xi.
\end{equation}
This step discards uncapped positive input cost; it never assigns a value to a vanishing mass times an infinite exponent. For supported finite-divergence pairs, a reference kernel carries no comparison mass. Exact zero eigenvalues are therefore included without altering this truncated argument.

Adding the scalar floors preserves the block eigenvectors and caps their exponents. Apply \eqref{eq:threshold} with $M=V$, then integrate the bounded low-space comparison masses over $0<t<\beta$. The projection identity
\[
V^*\Proj\bigl(V^{-*}(\ran U_t\oplus\ran W_t)\bigr)V
=
\begin{pmatrix}U_t&0\\0&W_t\end{pmatrix}
Q_t^{-1}
\begin{pmatrix}U_t^*&0\\0&W_t^*\end{pmatrix}
\]
gives exactly $Y$ in \eqref{eq:XY}. Eigenvalues of $B_{\rm reg}$ larger than one contribute only $O(T^{-1})$, and the uniform floor bounds limit the integral to $[0,\beta]$ up to a vanishing error. Equation~\eqref{eq:uniformlog} consequently identifies the subsequential output limit with $Y\leq H_\tau(\xi)$. Applying this to pairs approaching the physical supremum proves the upper bound for all four profile variants.

\subsection{A faithful realization with the exact helper marginal}
The reverse direction must realize compatible exponents by actual states; arbitrary abstract spectral flags cannot simply be presumed feasible. Let $U_i$ be orthonormal frames for the positive-rate spaces, with fixed positive raw rates $\gamma_{ij}$, not necessarily capped. Define
\begin{equation}\label{eq:whitenedframes}
\begin{gathered}
\Gamma_i=U_i^*\tau U_i,\qquad
Z_i=\sqrt\tau\,U_i\Gamma_i^{-1/2},\qquad
Q_i=Z_iZ_i^*,\qquad Q_r=I-Q_0-Q_1,\\
L_i=\tau U_i\Gamma_i^{-1}.
\end{gathered}
\end{equation}
Empty frames and matrices are allowed. Compatibility makes $Z_0,Z_1$ mutually orthonormal. Set
\begin{equation}\label{eq:physicalreference}
\begin{aligned}
\Delta_i(T)&=Z_i\Gamma_i^{-1/2}\diag(e^{-T\gamma_{ij}})\Gamma_i^{-1/2}Z_i^*,\\
E_{\rm ref}(T)&=Q_1+\tfrac12Q_r+\Delta_0(T)-\Delta_1(T),\\
A_0(T)&=\sqrt\tau\,E_{\rm ref}(T)\sqrt\tau,\qquad A_1(T)=\tau-A_0(T).
\end{aligned}
\end{equation}
For all sufficiently large $T$, $0<E_{\rm ref}(T)<I$. Thus both blocks are faithful and sum to exactly $\tau$.

For each label,
\[
A_i(T)=L_i\diag(e^{-T\gamma_{ij}})L_i^*+H_i(T),
\]
where $H_i(T)$ annihilates $U_i$ and converges to a matrix positive on its fixed complementary subspace. Fix an orthonormal frame $E_i$ for that complement and choose the continuous positive-square-root factor
\[
R_i(T)=E_i\bigl(E_i^*H_i(T)E_i\bigr)^{1/2}.
\]
Then $R_i(T)R_i(T)^*=H_i(T)$ and $M_i(T)=[L_i,R_i(T)]$ converges to an invertible matrix, with uniformly bounded inverse, and
\[
M_i(T)^*U_i=\begin{pmatrix}I\\0\end{pmatrix}.
\]
The threshold observation therefore recovers precisely the raw rates $\gamma_{ij}$ in the prescribed directions $U_i$, even when different rates are widely separated. The unused helper directions stay at nonzero limiting eigenvalues.

For a possibly singular limiting comparison, use
\begin{equation}\label{eq:comparisonregularization}
C_i(T)=(1-T^{-2})C_i+\tfrac12T^{-2}\tau.
\end{equation}
These are faithful with the exact marginal. The normalized input divergence tends to
\[
\sum_{i,j}\gamma_{ij}\,u_{ij}^*C_i u_{ij},
\]
and the normalized output tends to \eqref{eq:XY} with the raw rates capped at $\beta$ and $\alpha$. This lower construction is valid for the general noncommuting noise shapes in \eqref{eq:noise} because the logarithmic comparison was uniform.

\subsection{Padding and exact-input calibration}
Fix $\xi>0$ and a maximizing compact tuple of cost $s\leq\xi$. Its value is positive: a product construction gives $a\min(\xi,\beta)>0$. Thus some positive rate has positive comparison mass. If $s<\xi$, increase one such \emph{raw} rate by $(\xi-s)$ divided by that mass. The raw input coefficient becomes $\xi$. At every threshold the relevant low space can only enlarge, so its inverse-dual projection mass cannot decrease. After recapping, the input coefficient is still at most $\xi$. Optimality in \eqref{eq:Htau} then forces the output to remain exactly $H_\tau(\xi)$. This padding step is not an assertion that a finite-noise optimum has capped raw rates.

Multiply all raw rates by $h$ near one. Along the same physical family,
\[
\frac{D(C_T\Vert S_T(h))}{T}\longrightarrow h\xi
\]
uniformly on a fixed neighborhood of $h=1$. Indeed, the reference family depends on $h,T$ only through $hT$. On a fixed compact interval of positive $h$, the comparison regularization satisfies $C_T-C_{hT}=O(T^{-2})$ and the bounded-factor construction gives $\norm{\log S_{hT}}=O(T)$, uniformly. Replacing $C_T$ by $C_{hT}$ therefore changes the normalized divergence by $o(1)$; the bounded comparison-entropy terms also contribute $o(1)$. The raw-input limit at $s=hT$ is uniform here because $s\geq h_{\min}T\to\infty$. The finite-$T$ cost is continuous in $h$. For any prescribed $x_T/T\to\xi$, choose shrinking brackets $1\pm\eta_T$ whose separation dominates the uniform error and $|x_T/T-\xi|$. The intermediate value theorem supplies $h_T\to1$ with
\[
D(C_T\Vert S_T(h_T))=x_T.
\]
The threshold output limit along this \emph{same} path is $H_\tau(\xi)$. Eventually $h_T\in[1/2,3/2]$. On this interval the crossed-floor congruence comparison of the physical reference output with its capped model $B_T(h)$ has uniform constants. Hence their normalized logs differ by $o(1)$ in operator norm at both $h=h_T$ and $h=1$. The preparation states and the noise floors are evaluated at $T$ in both comparisons.

Let $\Gamma$ bound the fixed raw rates. Capping a rate at its opposite preparation exponent is $1$-Lipschitz, so its change under scaling by $h_T$ is at most $\Gamma|h_T-1|$. This bounds the ratio of the corresponding exponential terms between $e^{-d_T}$ and $e^{d_T}$ for $d_T=T\Gamma|h_T-1|$. The same bounds hold for the fixed floor and complementary terms. The positive sums and fixed congruence in the capped model give
\[
e^{-d_T}B_T(1)\preceq B_T(h_T)\preceq e^{d_T}B_T(1).
\]
Taking logs and dividing by $T$ gives an operator-norm difference of order $|h_T-1|$, which tends to zero. Combining the three comparisons shows that the normalized physical reference logs agree to $o(1)$ along the two paths. The comparison output state is identical in both relative entropies, so its self-entropy cancels and tracing the log difference against it preserves the leading output. No derivative of the physical channel and no global monotonicity of the finite-$T$ cost is used.

This gives the faithful exact-input lower bound; the other domains contain these pairs. At $\xi=0$, data processing and nonnegativity give the normalized value zero separately. These arguments, with the upper bound, prove \eqref{eq:limit}.

\subsection{Compactness, continuity, and the infinite-input end}
The feasible exponent and comparison sets are compact. Away from the finitely many eigenvalues of a limiting rate matrix, its spectral projections vary continuously; the bounded integrands in \eqref{eq:Bi} consequently converge under the integral. This proves continuity of $B_i$ even at rank changes, and existence of the maximum.

For $0\leq s\leq1$, scaling both rate matrices gives $B_i(sG)=sB_i(G)$ and scales $X,Y$ by $s$. Therefore, for $0<\xi<\zeta$,
\[
H_\tau(\xi)\geq\frac{\xi}{\zeta}H_\tau(\zeta),\qquad
0\leq H_\tau(\zeta)-H_\tau(\xi)\leq\zeta-\xi,
\]
where the last inequality uses $Y\leq X$. This proves the stated regularity. The sequential convergence already established and continuity of $H_\tau$ imply local uniform convergence by a compact-subsequence contradiction.

The product choice $G_0=\min(\xi,\beta)I$, $G_1=0$, $C_0=\tau$ proves the lower bound in \eqref{eq:elementarybounds}. The threshold support estimate in Appendix~\ref{app:envelope}, at multiplier zero, gives $Y\leq a\beta$ for every fixed finite helper, independently of the input budget. It also bounds any output subsequential limit when $x_T/T\to\infty$. For the matching exact-input lower bound when $x_T/T\to\infty$, put $r_T=1-(T+2)^{-2}$ and use faithful product states
\[
\rho_T=\diag(r_T,1-r_T)\otimes\tau,
\qquad \eta_T=\diag(s_T,1-s_T)\otimes\tau.
\]
For every sufficiently large $T$, continuity of the binary relative entropy on $0<s_T\leq r_T$ gives $s_T\in(0,r_T)$ with $D(\rho_T\Vert\eta_T)=x_T$: the cost is zero at $s_T=r_T$ and diverges as $s_T\downarrow0$. Moreover,
\[
x_T=r_T\log(1/s_T)+O(1),
\]
uniformly for $s_T<r_T$, since the binary entropy is bounded and $(1-r_T)\log[1/(1-s_T)]\leq(1-r_T)\log[1/(1-r_T)]$. Hence $-\log s_T/T\to\infty$. The reference output has limiting direction $P_1$ and crossed floor exponent $\beta$, while the comparison output tends to $P_0$; its mass on $\ker P_1$ is $1-c^2=a$. The uniform logarithmic reduction therefore gives output coefficient $a\beta$. This explicit scalar calibration proves the infinite-input assertion without applying the finite-$\xi$ calibration outside its stated regime. No bound uniform in a changing helper spectrum is used in the physical reduction.\qed

%% file: sections/B_scalar_and_envelope.tex
\section{Qubit calculation and the all-rank envelope}\label{app:scalar}
\subsection{The two compatible qubit directions}\label{app:qubit}
For $n=2$, compatibility permits either low modes in only one label, or one low direction in each label. In the first case $B_i=aG_i$, and the best value is the product branch $a\min(\xi,\beta)$.

In the second case, let $u,w$ be unit vectors with $u^*\tau w=0$. They arise as the kernels of
\[
A_0=\sqrt\tau P_\vartheta\sqrt\tau,\qquad
A_1=\sqrt\tau(I-P_\vartheta)\sqrt\tau
\]
for a rank-one orthogonal projector $P_\vartheta$. Put $h_i=\Tr A_i$. A direct two-dimensional calculation gives
\begin{equation}\label{eq:kernelmasses}
K_0=u^*\tau u=\frac{pq}{h_0},\qquad
K_1=w^*\tau w=\frac{pq}{h_1},\qquad
z=K_0+K_1=\frac{pq}{h_0h_1}.
\end{equation}
Since $h_0+h_1=1$ and $h_i\in[q,p]$,
\[
d\leq z\leq1,\qquad K_0K_1=\frac{dz}{4},\qquad
\max(K_0,K_1)=m(z),\qquad |u^*w|^2=1-z.
\]
The comparison $C_0=A_1$, $C_1=A_0$ simultaneously saturates the two kernel masses. Reversing the orientation assigns the larger mass $m(z)$ to label zero, whose exponent cap is $\beta$.

For general comparison masses $k=\Tr(C_0uu^*)\leq K_0$ and $\ell=\Tr(C_1ww^*)\leq K_1$, and rates $0\leq t_0\leq\beta$, $0\leq t_1\leq\alpha$, the input and output coefficients are
\begin{equation}\label{eq:twomode}
\begin{aligned}
X&=kt_0+\ell t_1,\\
Y&=B(z)(k+\ell)\min(t_0,t_1)
+a\bigl[k(t_0-t_1)_++\ell(t_1-t_0)_+\bigr].
\end{aligned}
\end{equation}
Indeed, the diagonal entries of the two-mode inverse Gram matrix are $B(z)$, while a remaining single mode has coefficient $a$.

Write $M_{\rm match}=(k+\ell)\min(t_0,t_1)$ for the input cost carried by matched rates. Equation~\eqref{eq:twomode} becomes
\[
Y=aX+[B(z)-a]M_{\rm match},\qquad
M_{\rm match}\leq\min\{X,\alpha z\},\qquad X\leq\Cap(z).
\]
The last bound follows from $X\leq\beta K_0+\alpha K_1\leq\alpha z+(\beta-\alpha)m(z)$. Since $B(z)\geq a$, maximizing these bounds subject to $X\leq\xi$ gives $Y\leq G_z(\xi)$. The opposite comparison $C_0=A_1$, $C_1=A_0$ attains this bound: first increase both rates together, then increase the label-zero rate in the orientation with mass $m(z)$. Any unused budget is handled by the exact-input construction of Appendix~\ref{app:fixed}. Thus \eqref{eq:Gz} has both an upper bound and a matching construction.

Now $B$ decreases, $w$ increases, and
\begin{equation}\label{eq:Lderivative}
w'(z)=B(z)^2,\qquad L'(z)=B(z)^2-a.
\end{equation}
Thus $L$ is maximized at $z_s$. Before $\xi=\alpha z_s$, the optimizer is $z=d$ or $z=\xi/\alpha$, according to whether that value lies in $[d,1]$. Up to $\Cap(z_s)$ it remains at $z_s$. Subsequently, $\Yfun$ increases while $L$ decreases, so the maximizing point is the boundary $z=\Cap^{-1}(\xi)$ until $\xi_s$. Beyond that point the product branch wins. This proves \eqref{eq:qubitcurve}. Solving the quadratic relation for $\Cap^{-1}$ gives \eqref{eq:Cinverse}. When $\alpha=\beta=\gamma$, one instead maximizes $B(z)\min(\xi,\gamma z)$, giving \eqref{eq:equalfloor}. When $p=q$, compatible directions are Euclidean orthogonal and $Y=aX$ throughout.

At $z=1$, $L'(1)=-ac^2$ and $m'(1)=p^2/r$, yielding \eqref{eq:upjump}. On the last curved branch,
\[
H'(\xi)=a+\alpha\frac{L'(z)}{\Cap'(z)},\qquad z=\Cap^{-1}(\xi).
\]
Here $L'\leq0$, $L''<0$, $\Cap'>0$, and $\Cap''<0$, so $H''<0$. The earlier branch slopes decrease to this branch. Finally, if the four helper blocks commute with nontracial $\tau$, their low spaces are distinct coordinate directions; the corresponding inverse Gram blocks are $aI$. The product construction attains the resulting bound \eqref{eq:commuting}.\qed

\subsection{A supporting inequality at each threshold}\label{app:envelope}
Let $\tau$ have condition number at most $K$, and let $U,W$ be arbitrary $\tau$-orthogonal subspaces. With the inverse-dual projection for these spaces, denote the output low mass by $g$, and set
\[
k=\Tr(C_0P_U),\qquad \ell=\Tr(C_1P_W),\qquad f=k+\ell.
\]
We claim that, for every $\lambda\geq0$,
\begin{equation}\label{eq:thresholdsupport}
\alpha(g-\lambda f)+(\beta-\alpha)(a-\lambda)_+k\leq\Phi(\lambda).
\end{equation}
Use the singular vectors of the cross-Gram matrix of $U,W$ to split their span into orthogonal principal-vector planes and possible singleton directions. For a plane with projector $P_j$, write $\tau_j$ for $P_j\tau P_j$ restricted to that plane and $t_j=\Tr\tau_j$. The normalized compression $\tau_j/t_j$ is a qubit density matrix with condition number at most $K$. There is no assumption that $\tau$ itself is block diagonal in these planes. Only compressed quadratic forms enter the bound.

On a paired plane, let $\omega=|u^*w|$ and $z=1-\omega^2$. Weighted orthogonality and the condition-number angle inequality give $z\geq d=4K/(K+1)^2$ \cite{LinSinnamon}. More explicitly, if $d_j=4\det(\tau_j/t_j)$, the two normalized kernel caps obey
\[
K_0+K_1=z,\qquad K_0K_1=d_jz/4,\qquad d_j\geq d,
\]
by the same calculation as \eqref{eq:kernelmasses}. Hence $K_0\leq m(z)$, after allowing the favorable orientation. Write $k_j,\ell_j$ for this plane's actual comparison masses, bounded by $t_jK_0,t_jK_1$. The inverse Gram diagonal is $B(z)$, so the plane contributes $B(z)(k_j+\ell_j)$ to $g$.

If $\lambda<a$, both mass coefficients in \eqref{eq:thresholdsupport} are positive. Replacing the actual masses by their caps bounds the plane contribution by
\[
t_j\bigl[\alpha(w(z)-\lambda z)+(\beta-\alpha)(a-\lambda)m(z)\bigr].
\]
If $\lambda\geq a$, the last term is absent and the contribution is at most $t_j\alpha(w(z)-\lambda z)_+$. A singleton contributes at most $t_j\beta(a-\lambda)_+$. Summing, with unused helper trace assigned the zero contribution, proves \eqref{eq:thresholdsupport}.

For compatible exponent matrices, let $k(t),\ell(t),g(t)$ be these quantities on the threshold spaces. After $t=\alpha$ only label-zero modes remain, with output $ak(t)$. If $\lambda<a$, nestedness gives
\[
\int_\alpha^\beta k(t)\dd t\leq(\beta-\alpha)k(s)
\quad\text{for every }0<s<\alpha.
\]
Average this inequality over $s$ and integrate \eqref{eq:thresholdsupport}:
\[
Y-\lambda X\leq\frac1\alpha\int_0^\alpha
\bigl[\alpha(g(s)-\lambda f(s))
+(\beta-\alpha)(a-\lambda)k(s)\bigr]\,\dd s
\leq\Phi(\lambda).
\]
If $\lambda\geq a$, the late contribution is nonpositive and may be discarded. Both cases yield
\begin{equation}\label{eq:allranksupport}
Y-\lambda X\leq\Phi(\lambda).
\end{equation}
The principal planes may change with $t$; the argument uses no simultaneous decomposition of the entire threshold schedule.

\subsection{The contact and finite-spectrum sharpness}
The support function of the scalar curves \eqref{eq:Gz} and of the product branch is exactly \eqref{eq:Phi}. Supporting-line duality therefore gives their least concave majorant. The curve $H$ is concave through $\xi_s$ from the left and then has the upward jump \eqref{eq:upjump}. Its upper concave boundary consists of $H$ through a unique contact and the tangent segment to $(\beta,a\beta)$.

For completeness, define
\[
R(z)=\Cap'(z)L(z)+(\beta-\Cap(z))L'(z).
\]
It is positive at the lower end $z_s$ (interpreted by a right limit if $z_s=d$), negative at $1$, and
\[
R'(z)=\Cap''(z)L(z)+(\beta-\Cap(z))L''(z)<0
\quad(z_s<z<1).
\]
This proves existence and uniqueness in \eqref{eq:contact}. Since $\Yfun'(z)>0$ and $L'(z_\dagger)<0$, the contact slope lies in $(0,a)$. Equations~\eqref{eq:envelope} and \eqref{eq:allrank} now follow from \eqref{eq:allranksupport}. At $\lambda=0$, $\Phi(0)=a\beta$, also proving the saturation bound used in Theorem~\ref{thm:fixed}.

To attain a point on the chord without prescribing the entire spectrum, let $\theta=(\beta-\xi)/(\beta-\xi_\dagger)\in(0,1)$. Take $M$ identical qubit contact blocks of weight $\theta/M$ and $L$ scalar product blocks of weight $(1-\theta)/L$. Choose positive integers $M,L$ so that
\begin{equation}\label{eq:tailoredweights}
\frac{\theta q}{M}\leq\frac{1-\theta}{L}\leq\frac{\theta p}{M}.
\end{equation}
Such integers exist because the allowed interval for $L$ has positive length growing with $M$. The resulting finite helper has condition number at most $p/q=K$. Equal direct-sum weights in the two states make their relative entropies weighted sums. The contact blocks contribute $(\xi_\dagger,H(\xi_\dagger))$, and the scalar blocks contribute $(\beta,a\beta)$, so the mixture attains the chord. Endpoints and the part below the contact are attained by the scalar or qubit helper directly. This construction deliberately changes the spectrum; it cannot be substituted for a proof at fixed $\tau_N$.\qed

%% file: sections/C_allocation_proof.tex
\section{Completion, rank bounds, and the allocation theorem}\label{app:allocation}
\subsection{A sharp trace-compression loss bound}
\begin{lemma}\label{lem:tracecompression}
Let commuting Hermitian matrices $\mathsf T,\mathsf D$ satisfy
$m_0I\preceq\mathsf T\preceq M_0I$ and $0\preceq\mathsf D\preceq d_0I$, with $m_0>0$. For every orthogonal projection $P$,
\begin{equation}\label{eq:traceloss}
\Tr(\mathsf T\mathsf D)-\Tr(\mathsf T P\mathsf D P)
\geq-\chi(M_0/m_0)d_0\Tr[\mathsf T(I-P)].
\end{equation}
For $M_0/m_0>2$, the coefficient cannot be decreased for this class of matrices.
\end{lemma}
\begin{proof}
If $M_0=m_0$, then $\mathsf T=m_0I$ and the left side of \eqref{eq:traceloss} is $m_0\Tr[\mathsf D(I-P)]\geq0$. Hence assume $M_0>m_0$.
Write $R_0=I-P$. Commutation gives
\[
\Tr(\mathsf T\mathsf D)-\Tr(\mathsf T P\mathsf D P)
=2\Tr(\mathsf T\mathsf D R_0)-\Tr(\mathsf T R_0\mathsf D R_0).
\]
Choose an orthonormal eigenbasis $v_j$ of $R_0\mathsf T R_0$ on $\ran R_0$, with eigenvalues $\mu_j\in[m_0,M_0]$. In a common eigenbasis of $\mathsf T,\mathsf D$, let their eigenvalues be $t_i,d_i$ and use weights $|\ip{v_j}{e_i}|^2$ as an expectation. The $j$th contribution is
\[
\mathbb E_j[(2t-\mu_j)d]\geq-d_0\mathbb E_j(\mu_j-2t)_+.
\]
The convex function $(\mu_j-2t)_+$ lies below its chord on $[m_0,M_0]$. Since $\mathbb E_jt=\mu_j$,
\[
\mathbb E_j(\mu_j-2t)_+\leq
\frac{(M_0-\mu_j)(\mu_j-2m_0)_+}{M_0-m_0}.
\]
This vanishes if $K=M_0/m_0\leq2$. Otherwise, after dividing by $\mu_j$ and writing $u=\mu_j/m_0$, maximize
\[
\frac{(K-u)(u-2)}{(K-1)u},\qquad 2\leq u\leq K.
\]
Its derivative is $(2K-u^2)/[(K-1)u^2]$, so the maximum at $u=\sqrt{2K}$ is $\chi(K)$. Summing proves \eqref{eq:traceloss}.

For sharpness take $\mathsf T=\diag(K,1)$, $\mathsf D=\diag(0,d_0)$, and $R_0=vv^*$ with squared low-coordinate weight
$(K-\sqrt{2K})/(K-1)$. Equality follows in the displayed calculation. In particular, for $K=4$ and $d_0=1$ the left side of \eqref{eq:traceloss} is negative. The unqualified inequality $\Tr(\mathsf T P\mathsf D P)\leq\Tr(\mathsf T\mathsf D)$ is false even for commuting $\mathsf T,\mathsf D$.
\end{proof}

\subsection{Completing partial low spaces}
For this subsection $\tau$ has exactly two positive eigenvalues $M_0,m_0$, with arbitrary multiplicities. Given a subspace $W$, let $F=(\tau W)^\perp$, and take $U\subseteq F$, $Z\subseteq W$. Let $g_{\rm cap}(U,Z)$ be the output low mass when both comparison masses saturate their $\tau$ caps. Saturation is feasible: $\sqrt\tau U$ and $\sqrt\tau Z$ are orthogonal, so a whitened comparison effect can be one on the former and zero on the latter. Define the excess above the single-mode baseline by
\[
\mathcal D(U,Z)=g_{\rm cap}(U,Z)-a\Tr[\tau(P_U+P_Z)].
\]
With $r=(M_0-m_0)/(M_0+m_0)$, put $b=a/(1-c^2r^2)$ and $\delta=\chi(M_0/m_0)(b-a)$.

\begin{lemma}[Simultaneous completion]\label{lem:completion}
The partial and full pairs obey
\begin{equation}\label{eq:completionloss}
\mathcal D(F,W)-\mathcal D(U,Z)
\geq-\delta\Tr[\tau(P_F-P_U+P_W-P_Z)].
\end{equation}
Consequently, for
\[
\mathcal K_\lambda(U,Z)=\beta(a-\lambda)\Tr(\tau P_U)
+\alpha(a-\lambda)\Tr(\tau P_Z)+\alpha\mathcal D(U,Z),
\]
\begin{equation}\label{eq:completionmargin}
\begin{aligned}
\mathcal K_\lambda(F,W)-\mathcal K_\lambda(U,Z)
\geq{}&[\beta(a-\lambda)-\alpha\delta]\Tr[\tau(P_F-P_U)]\\
&+\alpha[a-\lambda-\delta]\Tr[\tau(P_W-P_Z)].
\end{aligned}
\end{equation}
In particular, completion cannot decrease this supporting functional when $0\leq\lambda\leq a-\delta$.
\end{lemma}
\begin{proof}
Apply the two-projection decomposition to the high-eigenvalue spectral projection of $\tau$ and the orthogonal projection onto $\sqrt\tau W$. Its components reduce both projections and hence $\tau$. Each nontrivial two-dimensional component has one direction in $W$ and one in $F$; residual singleton components lie wholly in one of the two spaces. This is the standard Halmos geometry, not a decomposition of every comparison state or every spectral flag \cite{Halmos,FoulisJencovaPulmannova}.

In full orthonormal frames for $F,W$, define
\[
\mathsf T=\diag(F^*\tau F,W^*\tau W),\qquad
\mathsf D=\diag([Q_{F,W}^{-1}]_{00}-aI,[Q_{F,W}^{-1}]_{11}-aI).
\]
On each paired component, both diagonal inverse-Gram entries equal $a/(1-c^2\omega^2)$. Thus $\mathsf T$ and $\mathsf D$ commute in these component frames. On singletons $\mathsf D=0$. The weighted-angle bound $\omega^2\leq r^2$ gives
\[
m_0I\preceq\mathsf T\preceq M_0I,\qquad
0\preceq\mathsf D\preceq(b-a)I.
\]
The commutation here uses the \emph{two-eigenvalue} helper structure.

Let $J$ be the label-block-diagonal isometry selecting $U$ in $F$ and $Z$ in $W$, and put $P=JJ^*$. Inverse compression gives
\[
(J^*Q_{F,W}J)^{-1}\preceq J^*Q_{F,W}^{-1}J.
\]
This is the standard operator-Jensen inequality for the inverse function, or equivalently a Schur-complement inequality \cite{HansenPedersen}. Taking the trace against $J^*\mathsf TJ$ and subtracting the baseline yields
$\mathcal D(U,Z)\leq\Tr(\mathsf T P\mathsf D P)$; off-label inverse-Gram blocks do not enter the trace. The full excess is $\Tr(\mathsf T\mathsf D)$. Lemma~\ref{lem:tracecompression} gives \eqref{eq:completionloss}, because its missing trace is exactly the missing $\tau$ mass. Adding the baseline terms gives \eqref{eq:completionmargin}. The nonnegative-coefficient endpoint $\lambda=a$ is included when $\delta=0$.
\end{proof}

\subsection{A sharp bound for each mode count}\label{app:rankbounds}
Let $j=\rank G_1$. For $0\leq\lambda\leq a-\delta$, set
\begin{equation}\label{eq:Slambda}
S_\lambda=\max_{d\leq z\leq1}
[\Yfun(z)-\lambda\Cap(z)],\qquad A_\lambda=a-\lambda.
\end{equation}
Every tuple in \eqref{eq:Htau} for $\tau_N$ satisfies
\begin{equation}\label{eq:rankbound}
Y-\lambda X\leq K_j(\lambda),
\end{equation}
where
\begin{equation}\label{eq:Kj}
K_j(\lambda)=\begin{cases}
\dfrac{(N-j)\beta A_\lambda+jS_\lambda}{N},&j\leq N,\\[3pt]
\dfrac{(2N-j)S_\lambda+(j-N)\alpha A_\lambda}{N},&j\geq N.
\end{cases}
\end{equation}
The bound is sharp as a support bound in each rank class. Sharpness at the supporting input does not by itself solve every prescribed-input problem.

We now prove \eqref{eq:rankbound}--\eqref{eq:Kj}. Let $W=\ran G_1$, $F=(\tau_NW)^\perp$, and $j=\dim W$. Every early threshold pair $U_t,W_t$ lies in $F,W$, respectively. Define the threshold-level matrices
\[
B_0(t)=U_t[Q_t^{-1}]_{00}U_t^*,\qquad
B_1(t)=W_t[Q_t^{-1}]_{11}W_t^*.
\]
These are the integrands of $B_i(G)$ in \eqref{eq:Bi}, not the integrated matrices. For $0\leq\lambda\leq a-\delta$, the comparison coefficients in
\[
\alpha[g(t)-\lambda(k(t)+\ell(t))]+(\beta-\alpha)(a-\lambda)k(t)
\]
are nonnegative: they are
$\alpha(B_0(t)-aP_{U_t})+\beta(a-\lambda)P_{U_t}$ and
$\alpha(B_1(t)-aP_{W_t})+\alpha(a-\lambda)P_{W_t}$.
Replace the comparison masses by their feasible caps, then use Lemma~\ref{lem:completion} to bound the result by the \emph{same} $\mathcal K_\lambda(F,W)$ for every early threshold. Nestedness controls the late label-zero contribution exactly as in Appendix~\ref{app:envelope}. Hence
\[
Y-\lambda X\leq\mathcal K_\lambda(F,W).
\]
This includes intermediate rates, changing principal planes, complex frames, and empty or full cuts.

The two-projection decomposition of the full pair has high--low planes, each of trace $1/N$. Pair remaining high and low singleton eigenvectors to obtain $N$ planes in all. A plane with zero, one, or two $W$ directions contributes at most, respectively,
\[
\frac{\beta A_\lambda}{N},\qquad
\frac{S_\lambda}{N},\qquad
\frac{\alpha A_\lambda}{N}.
\]
If their counts are $n_0,n_1,n_2$, then $n_0+n_1+n_2=N$ and $n_1+2n_2=j$. Since
\[
2S_\lambda\geq2\Cap(1)A_\lambda\geq(\alpha+\beta)A_\lambda,
\]
replacing one zero-direction and one two-direction contribution by two one-direction bounds cannot lower the estimate. This gives \eqref{eq:Kj}; also $K_j\leq K_N$ for $j>N$ because $S_\lambda\geq\alpha A_\lambda$.

To see sharpness, choose a maximizer $z_\lambda$ of $S_\lambda$. In each normalized high--low plane use one of the following compatible configurations:
\begin{center}\small
\begin{tabular}{@{}clll@{}}\toprule
$W$ directions & Comparison $(C_0,C_1)$ & Exponents $(G_0,G_1)$ & $(X,Y)$ before weight $1/N$\\\midrule
$0$ & $(\tau_{\rm plane},0)$ & $(\beta I,0)$ & $(\beta,a\beta)$\\
$1$ & Opposite rank-one split & $(\beta P_U,\alpha P_W)$ & $(\Cap(z_\lambda),\Yfun(z_\lambda))$\\
$2$ & $(0,\tau_{\rm plane})$ & $(0,\alpha I)$ & $(\alpha,a\alpha)$\\\bottomrule
\end{tabular}
\end{center}
For the middle row, take the reference split from Appendix~\ref{app:qubit} and the opposite comparison, with
\[
\cos(2\vartheta)=-\frac{\sqrt{1-d/z_\lambda}}r.
\]
The kernel masses are $m(z_\lambda)$ and $z_\lambda-m(z_\lambda)$ in labels zero and one. For $j\leq N$, choose counts $(N-j,j,0)$; for $j\geq N$, choose $(0,2N-j,j-N)$. Direct summation attains $K_j(\lambda)$. Every constructed input coefficient is positive. The faithful realization and common-scale calibration in Appendix~\ref{app:fixed} turn these tuples into actual noisy pairs at the corresponding requested input sequence. This is support sharpness at a constructed input, not a fixed-rank profile formula at every input.\qed

\subsection{Completing the all-input proof}
Each term of \eqref{eq:finiteallocation} is physically achievable by common-weight direct sums of the qubit and product constructions. The same is true of every allocation in \eqref{eq:allocation}. Thus the finite maximum is at most the allocation maximum, which is at most $H_N$. It remains to prove the reverse upper bound.

For $\xi\leq y_a$, the all-rank envelope equals $H$, and replication attains $H$; the finite maximum contains this value at $m=N$. For $\xi\geq\beta$, use saturation. Take $y_a\leq\xi<\beta$ and a compact maximizer of rank $j=\rank G_1$. Rank zero gives $Y\leq a\xi$. Ranks above $N$ are dominated by rank $N$ at every allowed multiplier.

For $1\leq j\leq N$, write $y_j=\beta-N(\beta-\xi)/j$. If $y_a\leq y_j<\xi_s$, choose $\lambda=H'(y_j)\leq\lambda_a<a-\delta$. Strict concavity of the scalar supporting objective gives
$S_\lambda=H(y_j)-\lambda y_j$. Hence
\[
Y\leq\lambda\xi+K_j(\lambda)
=\frac{(N-j)a\beta+jH(y_j)}N.
\]
At $y_j=\xi_s$ or above, use $\lambda=0$, not a two-sided derivative at the corner. Since $S_0=a\xi_s$, this gives
\[
Y\leq\frac{(N-j)a\beta+ja\xi_s}N\leq a\xi.
\]
The same choices cover the dominating rank $N$.

It remains to defeat all ranks with $y_j<y_a$, for which the desired slope might leave the completion interval. Put
\[
\ell_0=\beta-y_a,\qquad J_0=H(y_a)+\lambda_a\ell_0-a\beta>0,\qquad
D_0=\frac{N(\beta-\xi)}{\ell_0},\qquad k_0=\lceil D_0\rceil.
\]
The positivity of $J_0$ follows because $y_a$ precedes the tangent contact. An under-anchor rank has $j<D_0$; if one exists with $j\geq1$, then $k_0\geq2$. At $\lambda_a$, its upper bound is
\[
U_j=a\beta-\lambda_a(\beta-\xi)+\frac jN J_0\leq U_{k_0-1}.
\]
Write $t_0=D_0-(k_0-1)\in(0,1]$. Then the feasible $k_0$th allocation has
\[
y_{k_0}=y_a+\frac{\ell_0(1-t_0)}{k_0},\qquad
R_{k_0}=\frac{(N-k_0)a\beta+k_0H(y_{k_0})}{N}.
\]
The function $E(h)=H(y_a)+\lambda_a h-H(y_a+h)$ is nonnegative, nondecreasing, and convex on $[0,\ell_0/2]$, because that interval remains in the concave branch by \eqref{eq:anchor}. Also $E(0)=0$. Exact subtraction and convexity give
\begin{equation}\label{eq:anchordefeat}
\begin{aligned}
N(R_{k_0}-U_{k_0-1})
&=J_0-k_0E\!\left(\frac{\ell_0(1-t_0)}{k_0}\right)\\
&\geq J_0-2E(\ell_0/2)\\
&=2H((\beta+y_a)/2)-H(y_a)-a\beta>0.
\end{aligned}
\end{equation}
Every under-anchor rank is therefore beaten by an actual feasible allocation. All rank classes are bounded by the finite maximum, proving Theorem~\ref{thm:allocation}. No multiplier outside the completion range and no interchange of maximum and minimum has been used.\qed

\subsection{The control point and explicit ranks}
At \eqref{eq:control}, $\Cap(d)=24/25<1$ and $\xi_s=9/5>3/2$. On the final curved branch,
\[
z(y)=\frac{2y^2}{3y-4/25+\sqrt{(3y-4/25)^2-8y^2}},\qquad
H(y)=\frac34y+\frac{3z(y)}{3+z(y)}-\frac34z(y).
\]
In particular,
\[
z(1)=\frac{71-\sqrt{41}}{100},\qquad
z(3/2)=\frac{217-\sqrt{2089}}{200}.
\]
The supplied exact rational interval arithmetic bounds these radicals and verifies \eqref{eq:anchorchecks}. The positive tangent residual places $y_a=1$ before $\xi_\dagger$. These are certificates of scalar hypotheses, not numerical certificates for the full matrix maximum.

For $N=2$, \eqref{eq:finiteallocation} leaves only the product branch, $H(\xi)$, and $[H(2\xi-2)+3/2]/2$ when the last is feasible. Up to $\xi=1$ the envelope gives $H$. On $[1,3/2]$, the rank-one tangent at $\lambda_a$ remains below $H$: their difference decreases and is positive at $3/2$ by the last anchor inequality. On $[3/2,9/5]$, the difference of the rank-one candidate and $H$ has derivative
\[
H'(2\xi-2)-H'(\xi)>0.
\]
The endpoint signs give a unique crossing. The rational enclosure retained in the source is
\[
1.5078395258455228083149281136527265
<\xi_c<
1.5078395258455228083149283618069103.
\]
On $[9/5,19/10]$ the rank-one candidate exceeds the product by $L(z(2\xi-2))/2\geq0$; beyond $19/10$ the product wins. This proves \eqref{eq:rankfour}. The same radical-interval controls bound the one-sided derivative difference by more than $47/1000$.

At $\xi=9/5$ for $N=2$, one may write
\[
H_2(9/5)=\frac{27}{20}
+\frac12\left(\frac{3z}{3+z}-\frac34z\right),
\qquad z=\frac{29-\sqrt{41}}{25}.
\]
For $N=4$, the $m=1$ candidate uses $y_1=6/5$ and $H(6/5)=729/775$; hence its value is $8433/6200$. Exact radical enclosures put the remaining three candidates strictly below it. The replayable certificate is included with the supporting sources.

\subsection{Adjacent integers and the rounding term}
For $\xi_\dagger<\xi<\beta$, relax the active fraction to $u>0$ and set
\[
\mathcal R(u)=a\beta+u\left[H\!\left(\beta-\frac{\beta-\xi}{u}\right)-a\beta\right]
\]
where its argument is nonnegative. Its derivative is
$H(y)+(\beta-y)H'(y)-a\beta$. The contact calculation makes this positive before $y=\xi_\dagger$, negative afterward until the final linear branch, and zero on that product branch. The unique higher maximum is at $u=\theta$. Consequently only the feasible integers immediately below and above $N\theta$, plus the product candidate, need be tested. Strictness gives envelope equality precisely on the integer grid.

Near $u=\theta$,
\[
\mathcal R'(\theta)=0,\qquad
\mathcal R''(\theta)=\frac{H''(\xi_\dagger)(\beta-\xi_\dagger)^2}{\theta}<0.
\]
Taylor expansion at the two adjacent grid points proves \eqref{eq:quantization}. Cubic terms can select either neighbor near a tie, but alter the quadratic distance minimum by only $O(N^{-3})$. On compact subintervals of the chord, the contact neighborhood and derivative bounds are uniform. This is a scalar consequence of the already established allocation equality; it supplies no joint $N,\varepsilon$ limit.\qed

%% file: sections/D_optimizer_reductions.tex
\section{Reductions for the finite-dimensional optimization}\label{app:reductions}
These reductions concern \eqref{eq:Htau} for a fixed finite helper. They do not replace the all-pairs physical argument or give a dimension-uniform noise estimate.

\subsection{One additional rate value}
Fix orthonormal eigenframes for $G_0,G_1$, a comparison $C$, and one ordering of all their eigenvalues. Keep every rate outside the original supports equal to zero; supported rates may decrease to zero. Every varied support is then a subspace of its original support, so $G_0\tau G_1=0$ remains valid throughout the restricted rate polytope. On the relative interior of an ordering cell, the sequence of threshold subspaces is fixed and both $X$ and $Y$ are linear functions of the rates; the same formulas extend continuously to its faces. The rate polytope consists of ordered variables with endpoints and caps in $\{0,\alpha,\beta\}$. Its vertices have only those values. An edge varies one tied group of rates between two successive fixed levels. Intersecting the polytope with the single constraint $X\leq\xi$ creates only old vertices and intersections of edges with $X=\xi$. A linear maximum on this intersection therefore has at most one additional value $t_*$. Choosing a cell containing a global maximum proves the assertion in Section~\ref{sec:fixed}. Ties and zero rates are retained, rather than removed by an assumed generic perturbation.

\subsection{The comparison effect and its scalar dual}
For fixed $G=(G_0,G_1)$ write $C_0=\sqrt\tau E\sqrt\tau$, $0\preceq E\preceq I$, and put
\begin{equation}\label{eq:dualdata}
\begin{gathered}
M=\sqrt\tau(B_0-B_1)\sqrt\tau,\qquad
N_0=\sqrt\tau(G_0-G_1)\sqrt\tau,\\
x_0=\Tr(\tau G_1),\qquad y_0=\Tr(\tau B_1).
\end{gathered}
\end{equation}
Then $X=x_0+\Tr(EN_0)$ and $Y=y_0+\Tr(EM)$. The fixed-rate optimum is
\begin{equation}\label{eq:effectdual}
\min_{0\leq\lambda\leq1}
\left\{y_0+\lambda(\xi-x_0)+\Tr(M-\lambda N_0)_+\right\}.
\end{equation}
Here $A_+$ denotes the positive part of a Hermitian matrix. The identity
$\max_{0\preceq E\preceq I}\Tr(EA)=\Tr A_+$ is the standard positive-part variational principle used in quantum hypothesis testing \cite[Section~2]{AudenaertEtAl}.

For completeness, the fixed-rate feasible set contains a zero-cost comparison: take $E$ zero on $\sqrt\tau\ran G_0$ and one on $\sqrt\tau\ran G_1$. These spaces are orthogonal by compatibility. The resulting value is also zero because $B_i\preceq G_i$. The fixed-rate value function is concave and nondecreasing, begins at zero, and is bounded by the input budget. Its supporting slopes can therefore be chosen in $[0,1]$. Finite-dimensional separation gives the dual equality, including the zero-budget endpoint by continuity; at that endpoint $\lambda=1$ is also admissible since $Y\leq X$. This explains the restricted multiplier interval in \eqref{eq:effectdual} without an unproved exchange of optimizations.

An extreme maximizing effect has at most one eigenvalue strictly between zero and one. Indeed, if its fractional spectral subspace has dimension $k\geq2$, the Hermitian perturbations supported there form a real space of dimension $k^2$. A nonzero perturbation can preserve the one active cost constraint, and sufficiently small perturbations of both signs remain effects. This contradicts extremality. If the cost constraint is inactive, the same argument needs no linear constraint. Thus an optimal leading comparison can satisfy
\begin{equation}\label{eq:rankcomparison}
\rank C_0+\rank C_1\leq n+1.
\end{equation}
This does not describe the faithful finite-$T$ regularizations, whose two blocks have full rank. After selecting the rate vertex above, optimize the comparison again: global optimality is preserved, so the one-free-rate and almost-projective conclusions can hold simultaneously.

In general the full answer has the order
\[
\max_{G\ \text{compatible}}\ \min_{0\leq\lambda\leq1}\ \Psi(G,\lambda;\xi).
\]
Putting the minimum outside gives the supporting-line concavification, not automatically the same prescribed-spectrum curve. The nonconcave qubit and finite-allocation examples make this distinction explicit.

\subsection{Algebraic structure of the leading problem}
For fixed dimension, the leading optimization admits a finite real-algebraic description. Split complex frame entries into real and imaginary parts, enumerate the finite rank and rate-ordering cells, and express orthonormality, positive semidefiniteness, and weighted compatibility by polynomial conditions. On each cell the threshold integrals are finite sums, linear in rate differences. The inverse of a threshold Gram matrix may be represented by the polynomial equation $QR=I$; its positive definiteness is uniform because $0<c<1$. Thus the graph of the optimum is semialgebraic by real quantifier elimination \cite[Theorem~2.1]{Basu}. With algebraic parameters and algebraic $\xi$, its value is algebraic.

This is a structural statement, not an efficient algorithm or a numerical certificate for a local maximum. It concerns the \emph{leading capped-rate problem}; it does not assert that finite-noise relative-entropy level sets are semialgebraic. The transcendental obstructions studied by Blakaj and Manai \cite{BlakajManai} make that distinction particularly important.

%% file: sections/E_evidence.tex
\section{Formal interfaces and evidence boundaries}\label{app:evidence}
Formal acceptance is frozen at 644 canonical modules on 14 November 2026. The table below summarizes the actual exported mathematical families at their recorded hypotheses. Module counts describe the evidence set, not a number of independent research theorems. The companion preserves the unchanged sources, native acceptance receipts and source-bound inventory; the original complete archive also retains the compiled objects.

\subsection{Accepted conclusions and domains}
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}p{0.22\textwidth}X X@{}}
\toprule
Article component & Accepted conclusions & Qualifications retained\\\midrule
Prescribed-spectrum profile &
Physical profile limits; attainment of the compact rate optimum; faithful exact-input paths attaining that leading value, with raw-rate padding; the general zero endpoint, supported/faithful exact and budget variants, local uniformity and the infinite-input endpoint. &
Canonical preparation coordinates in \texttt{SourceNoise}; arbitrary admitted noncommuting noise shapes and a fixed finite faithful helper. Separate model-transport wrappers are listed below.\\
Qubit profile &
General-parameter curve, later branches, contact and derivative statements, and nonconcavity at their recorded domains. &
Keep parameter, branch and endpoint restrictions. Numerical binary64 resolution is separate from analytic and formal validity.\\
Condition-number envelope &
The upper envelope and point-tailored finite-helper spectrum attainment. &
The tailored spectrum may depend on the input point and is fixed before taking the noise limit; this is not attainment for every prescribed spectrum.\\
Repeated-spectrum allocation &
The retained-rank upper/lower join, conditional allocation, exact certified control, rank-four switching, rank-eight value and rounding asymptotics. &
The sufficient anchor remains a premise. The noise limit is taken at fixed helper dimension before the dimension limit.\\
Optimizer structure &
An almost-projective optimum exists; the one-additional-rate reduction, correct nested max-then-min order, leading-graph semialgebraicity and algebraic profile values at algebraic matrix/scalar data. &
No general reversal of the optimization order, finite-noise entropy semialgebraicity or efficient optimizer is implied.\\
\bottomrule
\end{tabularx}
\end{center}

The physical domain is an arbitrary fixed finite faithful trace-one complex helper in canonical \texttt{SourceNoise} preparation coordinates, with the admitted noncommuting noise shapes. Helper faithfulness is distinct from supported versus faithful inputs. The accepted leading statements do not themselves supply singular-helper support removal or arbitrary-coordinate finite-noise transport.

In addition, for fixed controls on the recorded capped positive-semidefinite domain, both literal source operators $B_0(G),B_1(G)$ are continuous in operator norm across rank changes, ties, zero rates and empty cuts, without a common eigenbasis or continuous-frame premise. When $x(T)/T\to\infty$, the literal Bernoulli construction in Appendix~\ref{app:fixed} gives eventually faithful inputs with exact requested Umegaki input, the same prescribed helper marginal, and normalized output limit $(1-c^2)\beta$ for that same pair. Its formal proof derives the required superexponential reference decay. The source map identifies these declaration families and the import/audit entry \texttt{C149AuxiliaryManuscriptClosure.lean}.

\subsection{Remaining distinctions}
The unchanged source-bound inventory identifies assumptions, declarations and proof routes. Its original line bindings refer to the pre-editorial AP1 source; the companion records the subsequent editorial changes. The following limitations remain in force:
\begin{enumerate}
\item The full trace-compression inequality is formally proved at the recorded hypotheses. The optimal constant for every $K>2$, its literal $2\times2$ equality witness and the separate $K=4$ negative-loss example are not individually formalized.
\item Existence of an optimal almost-projective replacement and the useful rank/optimizer reductions are formally proved at the recorded hypotheses. The stronger universal assertion about \emph{every} extreme maximizing effect has no separate Lean export. Exact anchor values, margins and conditional allocation are formally proved; persistence throughout an open parameter neighborhood is not separately formalized.
\item The correct nested optimization and qubit least concave majorant are formally proved at the recorded hypotheses. The arbitrary-helper identification of the swapped order with its least concave majorant has no separate Lean export.
\item Arbitrary pure-pair canonicalization, singular helper-support removal, full finite-noise noisy-profile unitary covariance, supported singular-reference pinching DPI and general preparation-channel DPI lack complete identified exports. Accepted leading-rate inequalities do not establish these finite-noise or full-domain wrappers.
\item Literal retained-flag gain/spectrum and flag-forgetting-loss examples, full pair-set convexity and certain repeated-helper coordinate identities remain without separate exports, despite accepted envelope/contact/tailored-helper conclusions and direct-sum entropy identities.
\item Some short operator/rank/derivative/polytope identities and more general or differently quantified proof-route lemmas remain unexported. These include the uncapped infinite-exponent congruence route, the complementary square-factor construction, and literal uniform log/output-error/entropy estimates. Accepted capped-log, Loewner, Gram and subsequence arguments establish the selected conclusions by alternative routes. They do not verify every intermediate sentence in the displayed analytic proofs.
\end{enumerate}

A missing individual export is distinct from a missing mathematical argument. The analytic proofs above remain the article's written arguments. The inventory separately records exact formal counterparts, accepted alternative proofs of the same conclusion, unexported written routes and unmatched auxiliary assertions. Its occurrence counts overlap and are not counts of independent missing theorems. This editorial revision adds no Lean claim.

\subsection{Evidence access and exclusions}
The original acceptance was a complete 644-module cold run with no case-dependency reuse, accompanied by source/object bindings and a standard-axiom audit. Separate internal AI-assisted acceptance reviews recorded no must-fix. The companion retains those historical records, the detailed inventory and a current editorial source map. Static verification of their bytes and the scalar checks reported here do not constitute a new compiler run or external human peer review. External Lean/mathlib dependencies and historical environment paths are not a portable clean-machine release.

Exactly pure preparations, a helper dimension or spectrum changing during the noise limit, allocation outside the sufficient anchor, full finite-noise profile formulas, dimension-uniform convergence, finite-noise entropy semialgebraicity, efficient optimization and novelty/priority are not supplied by these formal results. The finite controls and formula plots are supplementary numerical evidence, not replacements for the analytic proofs.

\subsection{Research method and author contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst workflow, developed controls, and supervised research, criticism, repair, formalization, and publication preparation. AI systems contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, formalization, and writing. This attribution does not imply that Mark Gladden personally carried out every derivation.

The research process included repeated internal extension, criticism, blind-review, and scoped formalization passes. These were internal AI-assisted controls, not documented external human peer review. Catalyst scenarios were prompts for hypothesis generation, not evidence for the mathematical claims; this candidate does not establish the effectiveness of that method. The record does not provide a reliable aggregate compute total.

Broader pure-output and boundary/intercept findings remain in the original scientific archive and are not dependencies of the results here.

%% file: sections/F_acknowledgments.tex
\section*{Acknowledgments and availability}
The author acknowledges the researchers cited for the contraction frameworks, nonlinear information curves, spectral geometry, and operator inequalities used here, and the Lean and mathlib communities. Citation implies neither participation nor endorsement.

The editorial supplement contains the editable manuscript, figure code and data, review and change records, a source/version index, and the frozen 644-module Lean sources and acceptance receipts. The original complete archives retain the compiled objects and cumulative scientific lineage. The supplied comparison full texts were reused; original URLs identify additional comparisons. No public archive has been deposited. The supplement is an editorial and evidence companion, with no claim of a self-contained reproduced Lean build.